\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs,graphicx}
\usepackage[hmargin=0.94in,vmargin=0.80in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdfstartview=FitH}
\pdfinfoomitdate=1\pdftrailerid{}\pdfsuppressptexinfo=15
\allowdisplaybreaks[2]
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newcommand{\hyp}{\mathbb H^2}
\newcommand{\dd}{\,d}
\newcommand{\arcosh}{\operatorname{arcosh}}
\newcommand{\key}[1]{\par\smallskip\noindent\textbf{#1}\enspace\ignorespaces}
\title[Fuel for time travel in G\"odel's universe]{G\"odel's Estimate of the Fuel Required\\ for Time Travel Is Wrong}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{29 December 2026\qquad \href{https://doi.org/10.5281/zenodo.25771344}{DOI 10.5281/zenodo.25771344}}
\IfFileExists{Godels_Estimate_of_the_Fuel_Required_for_Time_Travel_Is_Wrong.zip}{%
  \immediate\pdfobj stream attr {/Type /EmbeddedFile /Params << /Size \pdffilesize{Godels_Estimate_of_the_Fuel_Required_for_Time_Travel_Is_Wrong.zip} >>} file {Godels_Estimate_of_the_Fuel_Required_for_Time_Travel_Is_Wrong.zip}%
  \edef\efstream{\the\pdflastobj}%
  \immediate\pdfobj{<< /Type /Filespec /F (Godels_Estimate_of_the_Fuel_Required_for_Time_Travel_Is_Wrong.zip) /UF (Godels_Estimate_of_the_Fuel_Required_for_Time_Travel_Is_Wrong.zip) /Desc (Lean sources, verification log and manuscript) /EF << /F \efstream\space 0 R >> >>}%
  \edef\effile{\the\pdflastobj}%
  \pdfnames{ /EmbeddedFiles << /Names [(Godels_Estimate_of_the_Fuel_Required_for_Time_Travel_Is_Wrong.zip) \effile\space 0 R] >> }%
  \newcommand{\leanarchive}{The accompanying ZIP is also embedded in this PDF.}%
}{\newcommand{\leanarchive}{The Lean archive accompanies this paper as a separate ZIP file.}}
\begin{document}
\begin{abstract}
In 1949 G\"odel estimated that a trip into the near past lasting one year on the traveller's clock would require about $10^{22}$ times the ship's mass in fuel. In 1981 Pfarr interpreted this estimate as the cost of launch and braking alone and calculated the additional cost of steering on circular paths. We prove a lower bound valid for all admissible paths. Even an ideal photon rocket must carry more than $1.6\times10^{41}$ times its delivered mass in fuel, more than $10^{19}$ times G\"odel's estimate. This comparison assumes a matter density of $10^{-30}\,\mathrm{g\,cm^{-3}}$ and charges the rocket for launch, steering and braking. For nearby returns to the same dust worldline, starting and ending at rest, we prove that the minimum fuel requirement grows as $\Theta(T^{-16})$ as the proper-time budget $T$ shrinks. Eight timelike geodesic arcs attain this order. Lean verifies a separate fourth-power bound that rules out G\"odel's inverse square. The sharp exponent also uses geometric arguments proved in the text.
\end{abstract}
\maketitle

\section{What the estimate counts}
In footnote 11 of his essay on relativity and idealistic philosophy, G\"odel estimates the fuel needed “in order to complete the voyage” at $10^{22}/t^2$ times the ship's weight, “if stopping, too, is effected by recoil” \cite{essay}. He adds, “This estimate applies to $t\ll10^{11}$.” Here $t$ counts years on the traveller's clock. A one-year trip lies well inside that range. The same note gives a minimum speed of $1/\sqrt2$ in units of light speed.

The title tests the estimate as an order of magnitude for the whole voyage. As a lower bound alone the inverse square survives. Pfarr \cite[pp.~1087--1089]{pf81} already identified the cost of maintaining a circular path. Could a different route make the inverse square sufficient? We exclude that possibility even when the number of impulses can grow as the trip shortens.

Work in the simply connected stationary model \cite{model}. Set $c=1$ and measure time in units $a=(8\pi G\rho)^{-1/2}$ at fixed mass density $\rho$. A test rocket leaves a comoving dust worldline and returns to it at or before departure. Initially and finally it is at rest relative to that dust. It carries its fuel and receives no outside force or resupply. Write $D>0$ for elapsed proper time, $T$ for its upper bound, and $-\delta\le0$ for the change of time on the dust line. The reference mass is the ship delivered at rest, excluding spent fuel.

Allow finitely many regular future timelike $C^2$ pieces, smooth up to their ends, and finitely many impulses. With $U$ the unit tangent, the photon rocket equation \cite{rocket,nat} gives
\begin{equation}\label{mass}
 A=\int\|\nabla_U U\|\dd\tau+\sum_j\arcosh(-g(U_j^-,U_j^+)),
 \qquad \frac{m_{\rm fuel}}{m_{\rm final}}=e^A-1.
\end{equation}
The sum includes launch and braking when impulsive. In the instantaneous rest frame the momentum radiated is at most the energy lost. Equality holds for a collimated photon beam. Integrating the resulting log mass loss gives \eqref{mass}, with the hyperbolic distance between velocities at each jump. We ignore the rocket's own gravitational field.

\begin{thm}\label{main}
Every such flight satisfies
\begin{equation}\label{four}
 e^A>\frac{1}{(4.096\times10^{17})D^4}.
\end{equation}
Consequently $(e^A-1)D^2$ tends uniformly to infinity as $D\downarrow0$.
\end{thm}

\begin{thm}\label{sharp}
For each fixed $0\le\delta<0.138$, the infima over flights with that displacement and $D\le T$ satisfy
\[
 \inf A=16\log(1/T)+O(1),\qquad
 \inf(m_{\rm fuel}/m_{\rm final})=\Theta(T^{-16})\qquad(T\downarrow0).
\]
The same orders hold if any strictly earlier arrival is allowed. The lower bound holds for every $\delta\ge0$.
\end{thm}

Theorem~\ref{main} needs neither an isoperimetric inequality nor a count of light rays. For Theorem~\ref{sharp}, Nolan's theorem \cite[Theorem 2]{nolan} supplies the count. To apply it to a continuously steered massive rocket we bound the change of spatial velocity between fast states.

\section{The equations and the cost between fast states}
Use the upper half-plane, $k=\sqrt2$, $\eta=dx/y$, $y>0$, and
\[
 g=-(dt+k\eta)^2+(dx^2+dy^2)/y^2+dz^2.
\]
Here $t$ is a coordinate. The dust follows $\partial_t$. Put $ds=dt+k\eta=\gamma\,d\tau$, $h=\log\gamma$ and $v=(X,Y,Z)$ for the orthonormal spatial velocity measured by the dust. Thus $\gamma^2(1-|v|^2)=1$. On free arcs the $t,x,z$ momenta conserve $\gamma,(X-k)/y,Z$. In fact the geodesic Lagrangian is half the metric quadratic form. Its $y$ equation, with dot denoting proper-time derivative, is
\[
 \frac{d}{d\tau}\left(\frac{\dot y}{y^2}\right)
  =\frac{k\gamma\dot x}{y^2}-\frac{\dot x^2+\dot y^2}{y^3}.
\]
These equations give $dv/ds=L(v)=(-(k-X)Y,(k-X)X,0)$.

At each impulse traverse the shortest velocity hyperboloid arc at fixed position. Parametrize the resulting path on $[0,1]$, flattening each piece at its ends by $u\mapsto 3u^2-2u^3$ on its local unit interval. Extend constantly outside. A prime now denotes this parameter derivative. Write $b$ for the accumulated cost in \eqref{mass} and set $V=s'\ge0$, $B=b'\ge0$. Then
\begin{align}
 (t',x',y',z')&=(1-kX,yX,yY,Z)V,\qquad \tau'=Ve^{-h},\label{position}\\
 v'&=L(v)V+e,\qquad p'=Be^{-h}.\label{motion}
\end{align}
The letter $e$ in \eqref{motion} denotes a vector control. The free derivative has been subtracted at the same state, so the covariant change of four-velocity has frame components $\gamma(h',h'v+e)$. On the inserted arcs this still holds with $V=0$. Differentiating the unit identity and using $v\cdot L(v)=0$ gives $\gamma^2 v\cdot e=h'$. The squared norm is therefore
\begin{equation}\label{force}
 B^2=(h')^2+\gamma^2|e|^2,\qquad |h'|\le B,\quad |e|\le p'.
\end{equation}

For lower bounds we may even drop $z,Z$ and the unit identity. Retain the horizontal equations, $X^2+Y^2\le1$, $|h'|\le B$ and $|e_1|,|e_2|\le p'$ separately. Require $h(0)=h(1)=0$, $\Delta x=\Delta y=0$, $\Delta t\le0$ and $S=\Delta s>0$, where $\Delta$ means final minus initial value. Here $\Delta b=A$ and $\Delta\tau=D$. This relaxed system is the class used below unless specified otherwise.

\begin{lem}\label{env}
For any interval $I=[l,r]$ write $E_I=\Delta_I p$. Then
\begin{equation}\label{envel}
 E_I\le2\exp\!\left(\frac{\Delta_I b-h(l)-h(r)}{2}\right).
\end{equation}
If $h\ge R$ at both ends, then $E_I\le 2\exp(A/2-2R)$.
\end{lem}
\begin{proof}
The two bounds $-h(i)\le b(i)-b(l)-h(l)$ and $-h(i)\le b(r)-b(i)-h(r)$ agree at some $i\in I$ by continuity and $|\Delta_I h|\le\Delta_I b$. Integrate $e^{-h}\,db$ using the first exponential up to that point and the second thereafter. Each integral is bounded by the common exponential. The journey to the first endpoint and from the second costs at least $h(l)+h(r)$ in total.
\end{proof}

\section{A direct disproof of the inverse square}
\begin{proof}[Proof of Theorem~\ref{main}]
First $S>3$. Indeed $|(\log y)'|\le V$, so the two ways round the closed projection give $\max y/\min y\le e^{S/2}$. If $S\le3$ this is at most $5$, since $e^{1/8}\le8/7$. With $m=\min y$,
\[
 \left(t+\frac{9x}{20m}\right)'=\left[1+\left(\frac{9y}{20m}-k\right)X\right]V\ge V/100.
\]
Integration contradicts the return conditions. Also $D>0$ since $h$ is bounded and $S>0$.

Set $R=-\log(400D)$ and call points with $h\ge R$ high. The remaining parts have total $s$-length at most $De^R=1/400$. Thus there is a first and last high point, $l$ and $r$. Their span $I$ includes all intervening dips in speed. We claim $E_I>1/2000$.

Suppose otherwise. The first integral of free motion gives a useful scale even for a steered flight. Set
\[
 J=\log y-\log(k-X),\qquad \lambda=e^{-J(l)},\qquad W=6(t+\lambda x).
\]
Since $J'=e_1/(k-X)$, its change from $l$ on $I$ has absolute value at most $3/2000$. Thus $|\lambda y-(k-X)|\le1/200$ there, using $k-X\le5/2$ and $e^{3/2000}\le501/500$. On either tail $\lambda y\le3$, since at the adjacent endpoint it is below $5/2$ and $\log y$ varies by at most $1/400$. Hence $W'\ge-24V$ on the tails.

On $I$ the derivative of $XY$ absorbs the possible loss when $X$ is near one. In detail,
\begin{align*}
 (W+XY+2p)'&\ge\{6(1-kX+\lambda y X)+(k-X)(X^2-Y^2)\}V\\
 &\ge\{6(1-X^2)-0.03+0.4X^2-2.5Y^2\}V\ge(9/25)V .
\end{align*}
The first line uses $|e_1Y+Xe_2|\le2p'$. Since $|XY|\le1/2$,
\[
 0\ge\Delta W\ge(9/25)(3-1/400)-1-1/1000-24/400>0.
\]
This contradiction proves the claim. Lemma~\ref{env} now gives $1/2000<2e^{A/2-2R}$. Squaring gives \eqref{four}, since $4000^2\cdot400^4=4.096\times10^{17}$.
\end{proof}

\section{A stronger finite bound}
The constant in \eqref{four} was chosen for an elementary proof. A second argument gives a more informative numerical comparison. Let $P$ be the length of the planar projection in $\hyp$, $Q=\oint\eta$ its signed area. We have $P\le S$ and $Q\ge S/k$ since $\Delta t=S-kQ\le0$. Hyperbolic isoperimetry gives
\[
 S^2\ge P^2\ge Q^2+4\pi Q,\qquad S\ge4k\pi .
\]
For signed area, split generic polygonal approximations at crossings into simple loops, use subadditivity of $\sqrt{u^2+4\pi u}$ for $u\ge0$, and pass to the limit. Subadditivity follows from concavity and the value at zero.

\begin{lem}\label{drift}
Every interval $I$ of a relaxed flight satisfies
\begin{equation}\label{dr}
 \Delta_I t\ge\tfrac13\Delta_I s-\tfrac{16}5-\tfrac{11}4 E_I .
\end{equation}
\end{lem}
\begin{proof}
Put $F=Y(10/9+kX/3+2X^2/9)$. On the unit disk $|F|\le8/5$ by $|XY|\le1/2$, and $|F_X|\le0.93$, $|F_Y|\le1.81$. The key identity is
\begin{align*}
 1-kX+\nabla F\cdot L
 &=\tfrac13+\tfrac23 X^2(1-X^2)\\
 &\quad +(k-X)(k/3+4X/9)(1-X^2-Y^2)\ge\tfrac13 .
\end{align*}
Now $(t+F)'\ge V/3-(11/4)p'$. Integrate and bound the endpoint difference.
\end{proof}

Take $R=\log(2/D)$. Outside the first-to-last high span $I$, at most two units of $s$ elapse and $t'\ge-0.42V$. Using just $S\ge17.7$ yields
\[
 \tfrac{11}{4}E_I\ge(17.7-2)/3-16/5-0.84>1.1,\qquad
 e^A>\tfrac1{25}e^{4R}>\frac{1}{2D^4}
\]
by Lemma~\ref{env}.

\key{One traveller year.} We adopt $\rho=10^{-30}\,\mathrm{g\,cm^{-3}}$, the value G\"odel used to estimate the rotation period \cite[p.~450]{model}, also noted by Ellis \cite[p.~1402]{ellis}. The fuel footnote refers to the observed mean density without giving a number. With $G=6.67430\times10^{-11}$ in SI units and $31\,557\,600$ seconds per Julian year, $a\simeq2.447\times10^{10}$ years. Even rounding down to $2.4\times10^{10}$ gives $e^A-1>1.65\times10^{41}$ from the stronger bound. We round down again in the table.

\begin{center}
\small
\begin{tabular}{@{}lr@{}}
\toprule
\textbf{One traveller year} & \textbf{Fuel-to-ship mass ratio}\\
\midrule
G\"odel's estimate (1949) & $10^{22}$\\
Rigorous lower bound & $1.6\times10^{41}$\\
\midrule
\textbf{Underestimation factor} & \textbf{Over 16 quintillion}~($1.6\times10^{19}$)\\
\bottomrule
\end{tabular}
\end{center}
The numerical comparison depends on density. For a fixed physical duration both fourth-power bounds on $e^A$ scale as $\rho^{-2}$. At $10^{-28}\,\mathrm{g\,cm^{-3}}$ the one-year bound from \eqref{four} drops from about $8.75\times10^{23}$ to $8.75\times10^{19}$, below G\"odel's figure. The stronger bound drops from $1.79\times10^{41}$ to $1.79\times10^{37}$, still above it. The exponent in Theorem~\ref{sharp} is independent of this choice.

\section{Why eight fast states are necessary}
\begin{lem}\label{chain}
A chain of positive total $s$-length made of free horizontal solutions of \eqref{position}--\eqref{motion}, returning to its starting point in $\hyp$ with $\Delta t\le0$, has at least eight pieces. Only $X^2+Y^2\le1$ is required.
\end{lem}
\begin{proof}
On each piece the horizontal speed $w_0=(X^2+Y^2)^{1/2}$ is constant. Give it vertical speed $\sqrt{1-w_0^2}$ to obtain a null geodesic. Its vertical endpoint need not match any prescribed height. In this proof primes denote $d/ds$. If $w_0>0$, the planar geodesic curvature is $k/w_0$, since the moving frame contributes $X$ to the angular speed $k-X$. Thus the projection is a circle of hyperbolic radius $\operatorname{arctanh}(w_0/k)$, by the curvature formula $\coth R$ and uniqueness of the curve with given initial tangent and constant curvature. Its distance $r_*$ from its start is at most $d_*=2\operatorname{arctanh}(1/k)$. A vertical ray has constant projection.

Use polar coordinates $(r_*,\phi)$ about that start. Replace $\eta$ by $(\cosh r_*-1)d\phi$ by changing $t$ to $u$ via a spatial potential. The difference of the forms is exact since they have the same exterior derivative on $\hyp$. Write $w=\sinh r_*\,\phi'$ and $b_*=k\tanh(r_*/2)\le1$. Cauchy--Schwarz and $w^2+(r_*')^2\le1$ give
\[
 u'=1-b_*w\ge\sqrt{1-b_*^2}\,|r_*'|,\qquad
 \Delta u\ge f(d)=\int_0^d\sqrt{1-k^2\tanh^2(q/2)}\,dq
\]
for endpoint distance $d$, including radial reversals. A planar outgoing null geodesic realizes equality. Its conserved angular momentum vanishes at the origin, so $w=b_*$ and $r_*'=\sqrt{1-b_*^2}$ up to $d_*$. Rotation chooses the desired endpoint. Since the polar form vanishes along the radial chord, the replacement increment in the original gauge is
\[
 f(d)-k\int_{\text{oriented chord}}\eta .
\]
Replace each piece in this way at common constant $z$, omitting zero chords. If every chord vanished, any nonconstant projected excursion would have positive $\Delta u$ by the absolute radial integral, and a stationary projection costs its full $s$-length. This would contradict $\Delta t\le0$.

Contract the chord polygon radially about its first vertex by a factor $\lambda\in[0,1]$. Distances do not increase, by convexity of distance in $\hyp$. The sum of replacement increments is continuous, nonpositive at $\lambda=1$, and positive for small positive $\lambda$. Indeed $f(d)\sim d$, the perimeter has a positive linear term and the signed area is $O(\lambda^2)$ by triangulation. At a nonzero root the replacements give a closed future lightlike path, so Nolan's theorem \cite{nolan} requires at least eight segments.
\end{proof}

\begin{lem}\label{gap}
Some $M>0$ has the following property for all relaxed flights. If $R\ge M$ and $De^R\le e^{-M}$, there are eight ordered points with $h\ge R$ and successive $p$-increments at least $2e^{-M}$.
\end{lem}
\begin{proof}
Otherwise choose counterexamples with $M\to\infty$. The low parts use at most $e^{-M}$ of $s$ and $S>3$. Starting with the first high point, repeatedly take the first later high point with $p$ at least $\epsilon=2e^{-M}$ above its previously selected value. The high set is compact and $p$ is continuous. At most seven points are selected. For consecutive selections $u<w$, let the span from $u$ end at the last high point $i\in[u,w]$ with $p(i)-p(u)\le\epsilon$. If $p(w)-p(u)=\epsilon$, the span includes $w$. End the final span at the last high point of the flight. Its $p$-increment is strictly below $\epsilon$, since otherwise another point would have been selected. The remaining braking tail lies outside the spans. Thus the spans cover the high set, have disjoint interiors and satisfy $E_I\le\epsilon$.

On the gaps $t'\ge(1-k)V$. Summing \eqref{dr} gives $S/3\le7(16/5)+o(1)$. Normalize the initial point to $(t,x,y)=(0,0,1)$ by translation and dilation. Bounded $S$ keeps positions in a compact set, since $|\Delta\log y|\le S$, $|X|\le1$ and $|t'|\le(1+k)V$. Pass to a subsequence with a fixed number of spans and convergent starting states and $s$-lengths for each.

On each span compare $(t,x,y,X,Y)$ with the free solution from its initial state evaluated at elapsed $s$. The free field is Lipschitz on a common compact box with constant $K$. The error is bounded by $\sqrt2 E_I e^{K\Delta_I s}$ by Gronwall's inequality. Equivalently, for the difference vector $d$ differentiate $e^{-K(s-s(l))}\sqrt{|d|^2+\xi^2}$ and bound its derivative above by $\sqrt2 p'$, then send $\xi\downarrow0$. This argument allows stationary parameter intervals. Gaps change positions and $t$ by $o(1)$, even if their velocity changes are large. Dropping zero lengths leaves a free chain of positive total length with at most seven pieces closing in $\hyp$ with $\Delta t\le0$. Lemma~\ref{chain} excludes it.
\end{proof}

\begin{proof}[Lower bound in Theorem~\ref{sharp}]
Take $R=-\log T-M$ with $T\le e^{-2M}$. Apply Lemma~\ref{gap}. Each of seven gaps between selected points costs at least $2R-2M$ by \eqref{envel}. The initial and final portions each cost at least $R$. Thus
\[
 A\ge16R-14M,\qquad T^{16}e^A\ge e^{-30M}.
\]
\end{proof}

\section{Eight timelike arcs suffice}
\begin{proof}[Upper bound in Theorem~\ref{sharp}]
Fix a planar speed $0<v<1$ and put $\tanh R_v=v/k$. A positively curved circle of radius $R_v$ traversed at that speed lifts to a free timelike arc by \eqref{position}--\eqref{motion}. Take a regular counterclockwise octagon of side $2R_v$ and replace each oriented side by the exterior semicircle on that diameter.

\IfFileExists{octfuel.pdf}{\par\smallskip\noindent
\begin{minipage}{.265\linewidth}\centering
\includegraphics[width=.96\linewidth]{octfuel.pdf}
\end{minipage}\hfill
\begin{minipage}{.70\linewidth}\small
\textbf{The return path at $v=0.999$.} The solid arcs are the projections of geodesic flights in the Poincar\'e disk. Dashes mark the chords used to compute the area. A rocket starting at a red vertex makes seven intermediate turns, then brakes at its starting vertex. Its arrival precedes departure by about $0.09368$ time units.
\end{minipage}\par\smallskip}{}

The half interior angle is $\alpha_v=\arcsin(\cos(\pi/8)/\cosh R_v)$ by the right triangle from the center to a vertex and a side midpoint. The polygon angle defect and the half-disk area give
\[
 \frac{\Delta t}{8}=\frac{\pi\sinh R_v}{v}
 -k\left(\frac{3\pi}{4}-2\alpha_v+\pi(\cosh R_v-1)\right).
\]
This computation adds signed areas, so it needs no disjointness assumption on the caps. As $v\uparrow1$ the total shift tends to
\[
 8\left[2k\left(\frac\pi8+\arcsin\frac{\cos(\pi/8)}{k}\right)-\pi\right]<-0.138.
\]
Indeed $\cos(\pi/8)/k=\sqrt{2+\sqrt2}/(2\sqrt2)<0.653282$, and the Taylor lower bound through degree seven gives $\sin(0.71192)>0.653285$. Use $3.14159<\pi<3.14160$ and $k<1.414214$.

Now decrease the central angle to $2\beta$, keeping the same radius and choosing the chord $d$ by $\sinh(d/2)=\sinh R_v\sin\beta$. The area contribution per side is
\[
 \frac{3\pi}{4}-2\arcsin\frac{\cos(\pi/8)}{\cosh(d/2)}
 +2\beta\cosh R_v-\pi+2\theta,\qquad
 \cot\theta=\cosh R_v\tan\beta .
\]
Here $\theta$ is the base angle of the isosceles triangle with vertex angle $2\beta$ at the arc center. Subtract its angle defect from the sector area to obtain the last three terms, with $\theta=0$ at $\beta=\pi/2$. For small positive $\beta$ the area is $O(\beta^2)$ whereas the dust time per arc is $2\beta\sinh R_v/v$. Thus the shift is positive there. By continuity the family attains $-\delta$ for each fixed $0\le\delta<0.138$ when $v$ is sufficiently close to one. The cutoff $0.138$ lies just below the limiting displacement of this single circuit. We make no claim of optimality for that cutoff. The lower bound holds for all $\delta\ge0$.

Choose $\gamma=8\pi/T$ and $v=\sqrt{1-\gamma^{-2}}$. Since $\sinh R_v/v=1/\sqrt{2-v^2}\le1$, we have $S\le8\pi$ and $D=S/\gamma\le T$. Write $r=\arcosh\gamma$. Launch and stop cost $r$ each. Every intermediate turn costs at most $2r$ by the triangle inequality through the dust velocity. Hence
\[
 A\le2r+7(2r)=16r,\qquad Te^r\le2T\gamma=16\pi<51.
\]
This gives $T^{16}e^A\le51^{16}$ for a feasible flight. Taking infima gives the claim. For exact duration solve $\Delta t+T-S/\gamma=-\delta$ and spend $T-S/\gamma$ at rest. This waiting time is nonnegative since $S\le8\pi=T\gamma$. Both endpoint signs persist for sufficiently small $T$.
\end{proof}

\key{A flight lasting exactly one year.} At the reference density take $T$ equal to one Julian year in model units and $\delta=T$. The traveller spends a year aboard and returns one year before departure on the dust clock. Solving the equation with the waiting time included gives $\beta\simeq1.394098444529573$ and a wait of about $0.11249$ years. At a vertex the incoming and outgoing tangents make a signed turn $\psi=2(\theta-\alpha)$, where $\alpha=\arcsin(\cos(\pi/8)/\cosh(d/2))$. The two velocities have the same $\gamma$, so their negative Lorentz product is $1+2(\gamma^2-1)\sin^2(\psi/2)$. Thus
\[
 A=2r+7\arcosh\!\bigl(1+2(\gamma^2-1)\sin^2(\psi/2)\bigr)\simeq437.262 .
\]
The fuel ratio is about $7.95\times10^{189}$, or roughly $10^{190}$. This is the cost of one explicit flight. The lower bound in Section~4 applies to every such flight. The gap between these numbers leaves the one-year minimum undetermined.

\section{Interpretation}
\key{Launch and braking.} We extend Pfarr's endpoint calculation \cite[eqs.~(42)--(43)]{pf81} to variable speeds. Put $\gamma_*=\max\gamma$ and $r_*=\arcosh\gamma_*$. For physical flights, $B$ dominates the absolute rate of change of rapidity. Indeed, differentiate the regularized rapidity $\arcosh(\gamma+\epsilon)$ for $\epsilon>0$. By Cauchy--Schwarz and \eqref{force}, $(h')^2=\gamma^4(v\cdot e)^2\le\gamma^2|v|^2(B^2-(h')^2)$. Using $1+\gamma^2|v|^2=\gamma^2$ gives $|h'|\le |v|B$. Hence $|\gamma'|\le\sqrt{\gamma^2-1}\,B$ and the absolute derivative of the regularized rapidity is at most $B$. Integrating up to a peak and back to rest and sending $\epsilon\downarrow0$ yields $A\ge2r_*$. As $\gamma_*\ge S/D\ge4\pi\sqrt2/D$, the corresponding lower bound on fuel is
\[
 \exp\!\bigl(2\arcosh(4\pi\sqrt2/D)\bigr)-1
 \sim 4(4\pi\sqrt2/D)^2 \qquad (D\downarrow0).
\]
For a constant cruising speed, launch and braking alone cost $2r_*$ in log mass. On a general flight the rise and fall may be spread over many burns.

Write $a_{\rm yr}$ for the time unit in years. With $D=t/a_{\rm yr}$ the last expression is about $7.56\times10^{23}/t^2$ at the reference density. Its coefficient scales as $\rho^{-1}$ and would match $10^{22}$ near $7.56\times10^{-29}\,\mathrm{g\,cm^{-3}}$. This density comparison is our own. The inverse-square interpretation is due to Pfarr.

\key{Earlier work.} Pfarr \cite[pp.~1087--1089]{pf81} separates the mass ratio for reaching the cruising speed and stopping from the mass ratio for maintaining a circular path. He explains why a craft cannot simply coast along a geodesic after launch. His equation (43) gives the approximate endpoint mass ratio $10^{22}/t^2$ with $t$ in years. Equations (44)--(45) give a minimum mass ratio of about $10^{12}$ for propulsion along the circle with light-speed exhaust, with duration free. In his illustration of a ship initially the size of Earth, the remaining radius is about 630 metres. Including the two endpoint burns reduces it to 210 metres \cite[p.~1089, n.~2]{pf81}. Neither figure describes a one-year optimum.

Malament \cite[n.~10]{mal87} credits Pfarr with a reconstruction of G\"odel's remark. For Malament's earlier work on integrated acceleration, see \cite{mal85}. The distinction between integrated energy per unit mass relative to the dust, $S=\int\gamma\,d\tau$, and integrated acceleration $A$ is particularly clear for a circular flight.

Traverse a positively oriented hyperbolic circle of area $Q>4\pi$ and perimeter $P=\sqrt{Q^2+4\pi Q}$ at fixed $z$ and dust speed $\beta=P/(kQ)<1$. Then $S=kQ$, $\Delta t=0$ and $D=\sqrt{Q(Q-4\pi)}$. As $Q\downarrow4\pi$, $S$ approaches its infimum $4\pi\sqrt2$ while $D\to0$. In our units Pfarr's equations (40)--(41) give the duration and the integrated acceleration along the circle, excluding endpoint burns,
\[
 D=\frac{4\pi\sqrt2\sqrt{1-\beta^2}}{2\beta^2-1},\qquad
 A_{\rm circ}=\frac{2\pi\beta(3-2\beta^2)}{(2\beta^2-1)\sqrt{1-\beta^2}} .
\]
To check the normalization, write $Q=2\pi(\cosh R-1)$ and $P=2\pi\sinh R$. The circle has geodesic curvature $\coth R$ in the hyperbolic plane. In the frame $y\partial_x,y\partial_y$, the planar covariant derivative per unit $s$ is $dv/ds+XJv$, where $J(X,Y)=(-Y,X)$. Indeed, the frame rotates at rate $X$ along the path. The free equation in Section~2 thus gives $kJv$ for this derivative, whereas the circle gives $\beta\coth R\,Jv$. The speed is constant, so \eqref{force} gives
\[
 A_{\rm circ}=\gamma\beta(k-\beta\coth R)S .
\]
Substitute $S=kQ$, $D=S/\gamma$ and $\beta\coth R=(2\beta^2+1)/(2k)$ to obtain the two formulas above.

Multiplication gives $D A_{\rm circ}\to8\sqrt2\pi^2$ as $\beta\uparrow1$. For a photon rocket, steering alone therefore contributes a mass factor $e^{A_{\rm circ}}$ exponential in $1/D$. The two endpoint burns contribute the separate factor $(1+\beta)/(1-\beta)$, of order $D^{-2}$. This calculation leaves open what other routes can achieve. Theorem~\ref{sharp} gives a power law after optimization over all admissible flights.

In 2010 Pfarr \cite[p.~1329]{pfarr} repeats the inverse square and attributes it to Ozsv\'ath and Sch\"ucking \cite{os}. Compare constant-speed orbits \cite{guide}, unrestricted total acceleration \cite{man,nat} and light signals \cite{nolan}. Here the time budget shrinks and the impulse count may grow. We make no priority claim.

\section{Verification}
\linespread{0.96}\selectfont

\leanarchive\ The Lean module \texttt{Rocket.lean} uses \texttt{Voyage.tangent}, \texttt{forces} and \texttt{project} to reduce the three-dimensional frame equations to \texttt{Flight}. The latter's \texttt{length}, \texttt{envelope}, \texttt{high\_span} and \texttt{obstruction} prove the estimates of Sections 2--3. The results \texttt{Voyage.quartic}, \texttt{oneYear} and \texttt{refutation} require no geometric lemma. In \texttt{oneYear} we assume $D\le1/(24\cdot10^9)$. Lean 4.28.0 and \texttt{leanchecker} checked the module. All 54 reports use only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

For Theorem~\ref{sharp}, \texttt{sharp\_lower} takes Lemma~\ref{gap} as an explicit hypothesis, and \texttt{sharp\_upper} takes a continuous family with the stated endpoint signs and feasible lifts at roots. Lean checks the cost inequalities and intermediate value step. \texttt{steady} gives Lemma~\ref{drift}. Theorems \texttt{long\_quartic} and \texttt{long\_year} assume $S\ge17.7$. The metric derivation, the physical rocket law, hyperbolic isoperimetry, the limiting geometry including Nolan's theorem, and the octagon construction are written proofs or external inputs. \texttt{Check.py} compares the area formula with a separate integration of the coordinate equations. At $v=0.999$ the semicircles give $\Delta t=-0.0936835235$ with position error below $2\times10^{-12}$. For the one-year example the script uses 85 decimal digits and bisects in $\beta$ before rounding. At ordinary double precision the speed rounds to one. A separate interval calculation checks opposite residual signs at $\beta=1.3940984445295729$ and $1.3940984445295730$ and places the fuel ratio between $7.9494$ and $7.9495$ times $10^{189}$. These are numerical checks.

\smallskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}
\clearpage
\begingroup\linespread{1.02}\selectfont
\endgroup
\end{document}